\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{strong-five-cdc}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{strong-five-cdc}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{appendix}{Appendix}{Appendices}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\newcommand{\F}{\mathbb F_2}
\newcommand{\K}{\mathbb F_2^2}
\newcommand{\sd}{\mathbin{\triangle}}

\newcommand{\df}{\operatorname{df}}
\newcommand{\pair}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\word}[1]{\texttt{#1}}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{strong-five-cdc}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{strong-five-cdc}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{strong-five-cdc}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{strong-five-cdc}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@CS10\endcsname{%
  Miroslav Chladn\'y and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/304}{\emph{Factorisation of snarks}}.
  Electron. J.~Combin. \textbf{17}(1) (2010), R32.}
\expandafter\def\csname paper@FH09\endcsname{%
  Herbert Fleischner and Roland H\"aggkvist.
  \href{https://doi.org/10.1016/j.disc.2008.05.018}{\emph{Circuit double covers in special types of cubic graphs}}.
  Discrete Math. \textbf{309}(18) (2009), 5724--5728.}
\expandafter\def\csname paper@HO13\endcsname{%
  Arthur Hoffmann-Ostenhof.
  \href{https://doi.org/10.1007/s00373-012-1169-8}{\emph{A note on 5-cycle double covers}}.
  Graphs Combin. \textbf{29}(4) (2013), 977--979.}
\expandafter\def\csname paper@HOZZ19\endcsname{%
  Arthur Hoffmann-Ostenhof, Cun-Quan Zhang and Zhang Zhang.
  \href{https://doi.org/10.1016/j.ejc.2019.06.006}{\emph{Cycle double covers and non-separating cycles}}.
  European J.~Combin. \textbf{81} (2019), 276--284.}
\expandafter\def\csname paper@HS26\endcsname{%
  Radek Hu\v{s}ek and Robert \v{S}\'amal.
  \href{https://arxiv.org/abs/2607.24724}{\emph{Exponentially many circuit double covers}}.
  arXiv:2607.24724 (2026).}
\expandafter\def\csname paper@JS17\endcsname{%
  Ligang Jin and Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.22014}{\emph{Petersen cores and the oddness of cubic graphs}}.
  J.~Graph Theory \textbf{84}(2) (2017), 109--120.}
\expandafter\def\csname paper@KMNS24\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/12333}{\emph{Cubic graphs with colouring defect 3}}.
  Electron. J.~Combin. \textbf{31}(2) (2024), P2.6.}
\expandafter\def\csname paper@KMNS25\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.procs.2025.10.292}{\emph{Colouring defect of strong snarks}}.
  Procedia Comput. Sci. \textbf{273} (2025), 149--155.}
\expandafter\def\csname paper@LHLZ23\endcsname{%
  Siyan Liu, Rong-Xia Hao, Rong Luo and Cun-Quan Zhang.
  \href{https://doi.org/10.1137/22M1472425}{\emph{5-cycle double covers, 4-flows, and Catlin reduction}}.
  SIAM J.~Discrete Math. \textbf{37}(1) (2023), 253--267.}
\expandafter\def\csname paper@LHLZ25\endcsname{%
  Xiaoyu Li, Rong-Xia Hao, Rong Luo and Cun-Quan Zhang.
  \href{https://doi.org/10.1016/j.disc.2025.114515}{\emph{Non-separating cycles and 5-cycle double covers}}.
  Discrete Math. \textbf{348}(9) (2025), 114515.}
\expandafter\def\csname paper@MS21\endcsname{%
  Edita M\'a\v{c}ajov\'a and Martin \v{S}koviera.
  \href{https://doi.org/10.7151/dmgt.2204}{\emph{Critical and flow-critical snarks coincide}}.
  Discuss. Math. Graph Theory \textbf{41}(2) (2021), 503--511.}
\expandafter\def\csname paper@MS25\endcsname{%
  Edita M\'a\v{c}ajov\'a and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.procs.2025.10.294}{\emph{Are there any permutation snarks on $6\pmod 8$ vertices?}}
  Procedia Comput. Sci. \textbf{273} (2025), 163--168.}
\expandafter\def\csname paper@S15\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.21798}{\emph{1-factor and cycle covers of cubic graphs}}.
  J.~Graph Theory \textbf{78}(3) (2015), 195--206.}
\expandafter\def\csname paper@S98\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1016/S0012-365X(97)00255-0}{\emph{Classifications and characterizations of snarks}}.
  Discrete Math. \textbf{188}(1--3) (1998), 183--203.}
\expandafter\def\csname paper@U26a\endcsname{%
  N.~Ulyanov.
  \href{https://arxiv.org/abs/2607.13225}{\emph{Graph Puzzles III.1: A proof of Sabidussi's compatibility conjecture with 4 colours}}.
  arXiv:2607.13225 (2026).}
\expandafter\def\csname paper@U26b\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04263}{\emph{Graph Puzzles III.3-preview: Oriented five-cycle double covers of snarks with colouring defect three}}.
  Hexagon preprint 2612.04263 (2026).}
\expandafter\def\csname paper@U26c\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00727}{\emph{Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks}}.
  Hexagon preprint 2612.00727 (2026).}
\expandafter\def\csname paper@U26d\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04264}{\emph{Graph Puzzles IV.4-preview: Hypohamiltonian permutation snarks of colouring defects 4 and 5}}.
  Hexagon preprint 2612.04264 (2026).}
\expandafter\def\csname paper@Xu14\endcsname{%
  Rui Xu.
  \href{https://doi.org/10.1007/s00373-012-1266-8}{\emph{Strong 5-cycle double covers of graphs}}.
  Graphs Combin. \textbf{30}(2) (2014), 495--499.}
\expandafter\def\csname paper@Z12\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1017/CBO9780511863158}{\emph{Circuit Double Cover of Graphs}}.
  Cambridge University Press, Cambridge, 2012.}

\title[Graph Puzzles III.2-preview: Strong five-cycle double covers]{Graph Puzzles III.2-preview: Strong five-cycle double covers}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles III.2-preview: Strong five-cycle double covers},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that a circuit $C$ of a connected cubic graph $G$ is a member of
a five-cycle double cover of $G$ if and only if $G-V(C)$ is
$3$-edge-colourable; the necessity of this condition was known. It
follows that every circuit of a critical snark or of a permutation snark
is a member of a five-cycle double cover. We also show that every
circuit of $G$ is a component of a member of a five-cycle double cover
whenever $G$ contains an induced $6$-circuit $H$ such that $G-E(H)$ has a
proper $3$-edge-colouring in which the six edges leaving $H$ receive the
colours $1,1,2,2,3,3$ in cyclic order. By a theorem of Karab\'a\v{s},
M\'a\v{c}ajov\'a, Nedela and \v{S}koviera, every snark of colouring
defect three contains such a $6$-circuit, so the strong five-cycle
double cover conjecture holds for these snarks as well. The proof of the
first result rests on a parity lemma, whose proof follows a recent proof
of Sabidussi's compatibility conjecture.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:introduction}

We prove the strong five-cycle double cover conjecture of
Hoffmann-Ostenhof \bothcite{HO13} for critical snarks, for permutation
snarks and for snarks of colouring defect three, and we characterise the
circuits of a connected cubic graph that are members of five-cycle
double covers (\cref{thm:exact}).

\begin{conjecturenn}[Hoffmann-Ostenhof {\citep{HO13}}]
For every circuit $C$ of a bridgeless cubic graph $G$ there is a
five-cycle double cover of $G$ in which $C$ is a component of a member.
\end{conjecturenn}

Here a \emph{circuit} is a connected $2$-regular
graph, and a \emph{cycle} is a graph in which every vertex has even
degree; we identify a cycle of $G$ with its edge set. A
\emph{$k$-cycle double cover} of $G$ is a family of at most $k$ cycles
of $G$, in which a cycle may occur twice, such that every edge of $G$
lies in exactly two members. In a cubic graph, every cycle is a union of
vertex-disjoint circuits. The conjecture combines two older ones, which
the monograph of Zhang \bothcite{Z12} states as Conjectures~4.1.4
and~1.5.1: the five-cycle double cover conjecture of Celmins and
Preissmann, by which every bridgeless graph has a five-cycle double
cover, and the strong cycle double cover conjecture, attributed to
Seymour, by which every circuit of a bridgeless cubic graph is a member
of a double cover by circuits.

We say that a cubic graph has the \emph{strong $k$-cycle double cover
property} if each of its circuits is a component of a member of some
$k$-cycle double cover. A \emph{snark} is a connected bridgeless cubic
graph of chromatic index four. For the three classes of snarks named
above, which are defined below, we prove the strong five-cycle double
cover property. In the first two classes every circuit is a
member of a five-cycle double cover, and our first theorem characterises
the circuits with this stronger property.

Throughout the paper graphs are finite, and parallel edges are allowed.
The graphs under study are loopless. Loops may arise when suppressing
vertices in the appendix or contracting a circuit $C$ of $G$ to form $G/C$. This graph is obtained from $G-E(C)$ by identifying the vertices of
$C$ with one another; it retains every edge of $G$ outside $C$, and the
chords of $C$ become loops. We write $\K$ for the two-dimensional vector space over
the field $\F$ with two elements. A \emph{$\K$-flow} on a graph assigns
to each edge an element of $\K$ so that, at every vertex, the values on
the incident edges sum to zero; a loop is incident twice with its
vertex. We call this requirement the \emph{flow condition} at the
vertex. A flow is \emph{nowhere-zero} if every edge has a nonzero value.
By a theorem of Tutte \citep[Theorem~C.1.4]{Z12}, a graph has a
nowhere-zero $\K$-flow if and only if it has a nowhere-zero $4$-flow,
and the results quoted below are stated in the latter form.

\begin{samepage}
\begin{restatable}[Prescribed circuit]{theorem}{prescribedcircuit}\label{thm:exact}
Let $G$ be a connected cubic graph and let $C$ be a circuit of $G$.
The following conditions are equivalent.
\begin{enumerate}
\item $G$ has a five-cycle double cover with $C$ as a member.
\item $G-V(C)$ has a proper $3$-edge-colouring.
\item $G-E(C)$ has a proper $3$-edge-colouring.
\item $G/C$ has a nowhere-zero $\K$-flow.
\end{enumerate}
\end{restatable}
\end{samepage}

\Needspace{4\baselineskip}
Theorem~2.4 of Xu \bothcite{Xu14} characterises the cycles that are
members of five-cycle double covers of an arbitrary graph, and the
implication from (i) to (ii) is a consequence of it. We give a direct
proof in \cref{sec:exact}. Xu's theorem strengthens the
characterisation of Hoffmann-Ostenhof \citep{HO13} for cubic graphs,
which is quoted as Theorem~1.5 in \citep{Xu14}. In the opposite
direction, Theorem~3.1 of Hoffmann-Ostenhof, Zhang and Zhang
\bothcite[-1.6cm]{HOZZ19} shows that (iv) implies (i) when $G-E(C)$ is
connected. Their theorem is stated for every cycle $C$ of a
$2$-edge-connected graph $G$ such that $G-E(C)$ is connected, and Li,
Hao, Luo and Zhang \bothcite{LHLZ25} give a further sufficient
condition for such a cycle to belong to a five-cycle double cover. At the other
extreme, if $C$ is a \emph{dominating}
circuit, that is, if $G-V(C)$ has no edges, then Corollary~7.1 of
\bothcite{U26a} makes $C$ a member of a five-cycle double cover.
\Cref{thm:exact} contains both results for circuits of cubic graphs and
needs no assumption on the components of $G-E(C)$.

The proof that (iii) implies (i) runs as follows. Identify the three
colours with the nonzero elements of $\K$. A proper $3$-edge-colouring
of $G-E(C)$ extends to a $\K$-flow $\varphi$ on $G$, and the edges with
$\varphi=0$ form a matching $Z_0$ contained in $C$. Suppose that
$G-E(C)$ has a set $J$ of edges such that the vertices incident with an
odd number of edges of $J$ are exactly the ends of the edges of $Z_0$.
Then $Y=Z_0\cup J$ is a cycle that meets $C$ exactly in $Z_0$, the flow
$\varphi$ is nowhere-zero on $G-Z_0$, and a construction of
Hoffmann-Ostenhof \citep{HO13} and Xu \citep[Theorem~2.2]{Xu14} extends
the pair $C,Y$ to a five-cycle double cover of $G$. A set $J$ of this
kind exists precisely when every component of $G-E(C)$ contains an even
number of ends of edges of $Z_0$. For connected $G-E(C)$ this holds for
every choice of $\varphi$, which is the situation of \citep{HOZZ19}. In
general the three colours can still be permuted separately on each
component of $G-E(C)$, and the permutations have to be chosen so that
all the parity conditions hold at once. \Cref{lem:word} shows that such
a choice always exists. Its proof follows that of Sabidussi's
compatibility conjecture in \citep[Theorem~1.1]{U26a} and uses a
counting lemma from that paper, which is proved there with the
Chevalley--Warning theorem.

We apply \cref{thm:exact} to two classes of graphs. A cubic graph $G$
is \emph{critical} if $G-\{u,v\}$ is $3$-edge-colourable for every edge
$uv$ of $G$. A \emph{cubic permutation graph} is a cubic graph with a
$2$-factor consisting of two induced circuits $A$ and $B$; its remaining
edges form a perfect matching between $A$ and $B$. A
\emph{critical snark} is a snark that is critical, and a
\emph{permutation snark} is a snark that is a cubic permutation graph.
Snarks are often required, in addition, to have girth at least five and
to be cyclically $4$-edge-connected; our results apply in particular to
such snarks.

\begin{restatable}[Critical and permutation graphs]{theorem}{criticalpermutation}\label{thm:classes}
Every connected critical cubic graph and every cubic permutation graph has a
five-cycle double cover with any prescribed circuit as a member.
In particular, critical snarks and permutation snarks have the strong
five-cycle double cover property.
\end{restatable}

A graph is \emph{hypohamiltonian} if it has no Hamiltonian circuit and
the deletion of any one vertex leaves a graph that has one. By a
theorem of Steffen \bothcite{S98} recalled in \cref{app:snark-classes},
every hypohamiltonian snark is critical, so \cref{thm:classes} applies
to these snarks. Fleischner and H\"aggkvist \bothcite{FH09} proved the
strong cycle double cover conjecture for hypohamiltonian cubic graphs:
in such a graph, every cycle that misses at least one vertex is a member
of a cycle double cover \citep[Exercise~6.4]{Z12}. For hypohamiltonian snarks,
\cref{thm:classes} makes a prescribed circuit a member of such a cover
with at most five cycles.

\Needspace{12\baselineskip}
Our third theorem concerns a \emph{hexagon}, that is, a circuit of
length six. If $H$ is an induced hexagon of a cubic graph, each vertex
of $H$ is incident with exactly one edge outside $H$, and we call these
six edges the \emph{spokes} of $H$.

\begin{restatable}[An induced hexagon]{theorem}{inducedhexagon}\label{thm:hexagon}
Let $G$ be a connected cubic graph with an induced hexagon
$H=v_0v_1\dots v_5v_0$. Suppose that $G-E(H)$ has a proper
$3$-edge-colouring in which the spokes at $v_0,\dots,v_5$ have colours
$1,1,2,2,3,3$, in this order. Then every circuit of $G$ is a component
of a member of a five-cycle double cover.
\end{restatable}

The hypothesis of \cref{thm:hexagon} describes the snarks of smallest
colouring defect. The \emph{colouring defect} $\df(G)$ of a bridgeless
cubic graph $G$, introduced by Steffen \bothcite{S15} under the name
$\mu_3(G)$, is the minimum number of edges of $G$ left uncovered by
three perfect matchings. Every snark has colouring defect at least
three \citep[Corollary~2.5]{S15}, and Theorem~3.3 of Karab\'a\v{s},
M\'a\v{c}ajov\'a, Nedela and \v{S}koviera \bothcite{KMNS24}
characterises the snarks that attain this bound: a snark $G$ has
$\df(G)=3$ if and only if it contains an induced hexagon $H$ such that $G-E(H)$ has a
proper $3$-edge-colouring in which the spokes receive the colours
$1,1,2,2,3,3$ in cyclic order.

\begin{restatable}{corollary}{defectthree}\label{cor:defect}
Every snark of colouring defect three has the strong five-cycle double
cover property.
\end{restatable}

That every snark of colouring defect three has a five-cycle double
cover was known. Corollary~2.4 of Jin and Steffen \bothcite{JS17} gives
such a snark a $2$-factor with at most two odd circuits, and by a
theorem of Huck and Kochol \citep[Theorem~4.2.3]{Z12} every bridgeless
cubic graph with such a $2$-factor has a five-cycle double cover. For
several other families of snarks the five-cycle double cover conjecture
was verified by Liu, Hao, Luo and Zhang \bothcite{LHLZ23} with a method
based on nowhere-zero $4$-flows and Catlin's reduction. Snarks
of colouring defect three are abundant: of the $64\,326\,024$ cyclically
$4$-edge-connected snarks of girth at least five with at most $36$
vertices, all but $586$ have colouring defect three
\citep[Table~1]{KMNS24}.

In the proof of \cref{thm:hexagon} we treat a circuit $C$ according to
its position relative to $H$. In most cases $G-V(C)$ turns out to be
$3$-edge-colourable, and \cref{thm:exact} makes $C$ a member of a
five-cycle double cover. In the remaining cases we construct, directly
from the colouring of $G-E(H)$, a five-cycle double cover one of whose
members is the union of $C$ and a cycle vertex-disjoint from $C$; when
$C$ is disjoint from $H$, this cycle is $H$ itself.

The paper is organised as follows. \Cref{sec:balancing} contains the
parity lemma, and \cref{sec:exact} the proofs of
\cref{thm:exact,thm:classes}. \Cref{sec:hexagon,sec:disjoint} deal with
the circuits that meet $H$ and with those that are disjoint from $H$,
and \cref{sec:conclusion} completes the proofs of \cref{thm:hexagon}
and \cref{cor:defect} and describes the hexagons of a snark that are
members of five-cycle double covers.
\Cref{app:snark-classes} describes how the classes of snarks considered
here are related and states a conjecture on the colouring defect of
critical and permutation snarks.

\subsection{Formalisation}
A \href{https://github.com/gexahedron/graph-puzzles-lean/blob/82fec6e1cab396ec4a4a1b13aed75f0384920d8f/GraphPuzzles/Claims/StrongFiveCycleDoubleCover.lean}{Lean formalisation}
contains \cref{thm:classes}, \cref{thm:hexagon}, \cref{cor:defect} and
the equivalence of conditions \textup{(i)}--\textup{(iii)} of
\cref{thm:exact}; condition \textup{(iv)} is not formalised.

\subsection{Statement of AI use}
The proofs in this paper were produced in a continuous dialogue with AI,
building upon the work in \citep{U26a}.

\section{A parity lemma for cyclic sequences}\label{sec:balancing}

The implication from (iii) to (i) in \cref{thm:exact} rests on
\cref{lem:word} below. Given a cyclic sequence, the lemma selects one of
three alternatives for each element occurring in the sequence so that
several parity conditions hold simultaneously. At the end of the
section we recall the criterion for the existence of a $T$-join.

For $x=(x_1,x_2)$ and $y=(y_1,y_2)$ in $\K$, put
\[
  \pair{x}{y}=x_1y_2+x_2y_1,\qquad q(x)=x_1x_2.
\]
The form $\pair{\cdot}{\cdot}$ is bilinear, symmetric and alternating,
and
\begin{equation}\label{eq:quadratic}
  q(x+y)=q(x)+q(y)+\pair{x}{y}.
\end{equation}
The function $q$ detects when every vector occurs an even number of
times in a list. Let $z_1,\dots,z_{2m}$ be vectors of $\K$. By
\citep[Lemma~2.2]{U26a}, each of the four vectors of $\K$ occurs an even
number of times among $z_1,\dots,z_{2m}$ if and only if
\begin{equation}\label{eq:parity}
  \sum_{k=1}^{2m}z_k=0\qquad\text{and}\qquad\sum_{k=1}^{2m}q(z_k)=0.
\end{equation}

Lemma~5.1 of \citep{U26a} states the following. Let $U$ be a finite set
and, for every ordered pair $(u,v)$ of distinct elements of $U$, let
$\beta_{uv}:\K\times\K\to\F$ be a bilinear map such that
$\beta_{uv}(r,s)=\beta_{vu}(s,r)$ for all $r,s\in\K$. Then the number of
families $(t_u)_{u\in U}$ of nonzero vectors of $\K$ that satisfy
$\sum_{v\ne u}\beta_{uv}(t_u,t_v)=0$ for every $u\in U$ is odd; in
particular, such a family exists. We use this lemma in the following
form, in which an arbitrary set of three elements takes the place of
the set of nonzero vectors.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:balancing}
Let $U$ be a finite set and let $\Sigma$ be a set with three elements.
For every ordered pair $(u,v)$ of distinct elements of $U$, let
$\beta_{uv}:\Sigma\times\Sigma\to\F$ be a function such that
\[
  \beta_{uv}(r,s)=\beta_{vu}(s,r)\quad(r,s\in\Sigma),\qquad
  \sum_{s\in\Sigma}\beta_{uv}(r,s)=0\quad(r\in\Sigma).
\]
Then there are elements $t_u\in\Sigma$, one for each $u\in U$, such that
\[
  \sum_{v\ne u}\beta_{uv}(t_u,t_v)=0\qquad(u\in U).
\]
\end{lemma}

\begin{proof}
Identify $\Sigma$ with $\K\setminus\{0\}$. Any two of the three nonzero
vectors form a basis of $\K$, and the third is their sum. A function
$\K\setminus\{0\}\to\F$ therefore extends to a linear map $\K\to\F$
exactly when its three values sum to zero, and the extension is then
unique. Fix distinct $u,v\in U$. For each $r$, the values
$\beta_{uv}(r,s)$ with $s\in\Sigma$ sum to zero by hypothesis. For each
$s$, the values $\beta_{uv}(r,s)=\beta_{vu}(s,r)$ with $r\in\Sigma$ sum
to zero by the hypothesis on $\beta_{vu}$. Consequently $\beta_{uv}$
extends uniquely to a bilinear map $\K\times\K\to\F$, and by uniqueness
the extensions inherit the symmetry
$\beta_{uv}(r,s)=\beta_{vu}(s,r)$. The lemma quoted above now provides
nonzero vectors $t_u\in\K$ with $\sum_{v\ne u}\beta_{uv}(t_u,t_v)=0$ for
every $u\in U$. As elements of $\Sigma$, they have the required
property.
\end{proof}

Now let $w_0,\dots,w_{n-1}$ be a cyclic sequence of elements of a finite
set $U$, and for $u\in U$ let $I_u=\{i:w_i=u\}$ be the set of positions
of $u$. Positions are read modulo $n$. We picture the positions as the
vertices of a circuit in which an edge joins position $i$ to position
$i+1$, and we shall give this edge a colour $x_i\in\K$. The two edges at
position $i$ then have the colours $x_{i-1}$ and $x_i$.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:word}
Let $U$ be a finite set, let $\Sigma$ be a set of three elements,
and let $w_0,\dots,w_{n-1}$ be a cyclic sequence of elements of $U$.
For each $u\in U$ and $t\in\Sigma$,
let $\Delta_{u,t}:I_u\to\K\setminus\{0\}$ be a function such that
\begin{equation}\label{eq:patterns}
  \sum_{i\in I_u}\Delta_{u,t}(i)=0\quad(t\in\Sigma),\qquad
  \sum_{t\in\Sigma}\Delta_{u,t}(i)=0\quad(i\in I_u).
\end{equation}
Then there are elements $t_u\in\Sigma$, one for each $u\in U$, and
vectors $x_0,\dots,x_{n-1}\in\K$ such that
\[
  x_{i-1}+x_i=\Delta_{w_i,t_{w_i}}(i)
\]
for every position $i$ and such that, for every $u\in U$, each of the
four vectors of $\K$ occurs an even number of times in the list of the
$2|I_u|$ vectors $x_{i-1},x_i$ with $i\in I_u$.
\end{lemma}

\begin{proof}
We choose the elements $t_u$ by \cref{lem:balancing}, define the vectors
$x_i$ as partial sums, and verify the evenness with the criterion
\eqref{eq:parity}.

Compare positions in the order $0<1<\dots<n-1$. For distinct $u,v\in U$
and $t,s\in\Sigma$, define
\[
 \beta_{uv}(t,s)=
 \sum_{\substack{i\in I_u,\ j\in I_v\\j<i}}
   \pair{\Delta_{u,t}(i)}{\Delta_{v,s}(j)}.
\]
Each pair $(i,j)\in I_u\times I_v$ satisfies exactly one of $j<i$ and
$i<j$. By the symmetry of the form and the first condition in
\eqref{eq:patterns},
\[
 \beta_{uv}(t,s)+\beta_{vu}(s,t)
 =\pair{\sum_{i\in I_u}\Delta_{u,t}(i)}
        {\sum_{j\in I_v}\Delta_{v,s}(j)}=0.
\]
The second condition in \eqref{eq:patterns} gives
$\sum_s\beta_{uv}(t,s)=0$. By \cref{lem:balancing}, there are elements
$t_u\in\Sigma$ with $\sum_{v\ne u}\beta_{uv}(t_u,t_v)=0$ for every
$u\in U$. Write $y_i=\Delta_{w_i,t_{w_i}}(i)$ and set
\[
  x_{-1}=0,\qquad x_i=\sum_{j=0}^{i}y_j.
\]
Then $x_{i-1}+x_i=y_i$ for $0\le i\le n-1$. The first condition in
\eqref{eq:patterns}, summed over $u$, shows that the sum of all $y_i$ is
zero. Hence $x_{n-1}=0=x_{-1}$, in agreement with the reading of
positions modulo $n$.

Fix $u\in U$ and consider the $2|I_u|$ vectors $x_{i-1},x_i$ with
$i\in I_u$. Their sum is $\sum_{i\in I_u}y_i=0$. By
\eqref{eq:quadratic}, applied to $x_i=x_{i-1}+y_i$, we have
$q(x_{i-1})+q(x_i)=q(y_i)+\pair{y_i}{x_{i-1}}$, and
$x_{i-1}=\sum_{j<i}y_j$. Therefore
\begin{align*}
 \sum_{i\in I_u}\bigl(q(x_{i-1})+q(x_i)\bigr)
 &=\sum_{i\in I_u}q(y_i)
   +\sum_{\substack{i\in I_u\\j<i}}\pair{y_i}{y_j}\\
 &=q\left(\sum_{i\in I_u}y_i\right)
   +\sum_{v\ne u}\beta_{uv}(t_u,t_v)=0.
\end{align*}
For the second equality, split the double sum according to the element
$w_j$. The terms with $j\in I_u$ combine with the values $q(y_i)$ into
$q\bigl(\sum_{i\in I_u}y_i\bigr)$ by repeated application of
\eqref{eq:quadratic}, and the terms with $j\in I_v$ for a fixed
$v\ne u$ sum to $\beta_{uv}(t_u,t_v)$. Both summands in the last line
vanish, the first because $\sum_{i\in I_u}y_i=0$. By the criterion
\eqref{eq:parity}, each vector of $\K$ occurs an even number of times
among the vectors $x_{i-1},x_i$ with $i\in I_u$.
\end{proof}

\Cref{lem:word} is the form of the argument in the proof of
\citep[Theorem~1.1]{U26a} that depends on the functions $\Delta_{u,t}$
only through the two properties \eqref{eq:patterns}. There the cyclic
sequence is the sequence of vertices passed by an Euler tour, and the
functions $\Delta_{u,t}$ are given explicitly; they satisfy
\eqref{eq:patterns} by Lemma~4.1 of that paper, the second condition
because they are linear in $t$. The partial sums in the proof above are
those of \citep[Lemma~3.1]{U26a}, and the functions $\beta_{uv}$ are
those of \citep[Lemma~4.2]{U26a}.

For a set $J$ of edges of a graph, the \emph{boundary} of $J$ is the set
of vertices incident with an odd number of edges of $J$. An edge set
with boundary $T$ is called a \emph{$T$-join}.

\Needspace{8\baselineskip}
\begin{lemma}[$T$-joins]\label{lem:join}
Let $R$ be a graph and let $T$ be a set of its vertices. There is an
edge set $J\subseteq E(R)$ with boundary $T$ if and only if every
component of $R$ contains an even number of vertices of $T$.
\end{lemma}

\begin{proof}
If $J$ has boundary $T$ and $R'$ is a component of $R$, then the graph
with vertex set $V(R')$ and edge set $J\cap E(R')$ has an even number of
vertices of odd degree, and these are the vertices of $T$ in $R'$. For
the converse, every spanning tree of a connected graph contains a
$T'$-join for every set $T'$ consisting of an even number of its
vertices \citep[Lemma~A.2.17]{Z12}. Applying this to each component $R'$
of $R$ with $T'=T\cap V(R')$ and taking the union of the edge sets
obtained gives $J$.
\end{proof}

\section{A prescribed circuit as a member}\label{sec:exact}

In this section we prove \cref{thm:exact,thm:classes}. The three colours
of a proper $3$-edge-colouring are identified with the three nonzero
vectors of $\K$; three such vectors sum to zero exactly when they are
distinct.

\Needspace{9\baselineskip}
\prescribedcircuit*
\begin{proof}
We show that (i) implies (ii), that (ii), (iii) and (iv) are equivalent,
and that (iii) implies (i).

Assume (i). We give a direct proof of this special case of
\citep[Theorem~2.4]{Xu14}, allowing parallel edges. Assign distinct
vectors of $\K$ to the at most four members other than the prescribed
copy of $C$. Colour each edge of $G-V(C)$ by the sum of the two vectors
assigned to the members covering it. This sum is nonzero.
At a vertex outside $C$ the three incident edges have six covering
incidences in all, and each member contributes either two or none.
Thus exactly three members occur. Each covers a different pair of
edges, since two covering the same pair would leave only one member to
cover the third edge twice. The three pairwise sums of their distinct
vectors are distinct, so the colouring is proper.

A proper $3$-edge-colouring of $G-E(C)$ restricts to one of $G-V(C)$.
Conversely, let a proper $3$-edge-colouring of $G-V(C)$ be given. The
other edges of $G-E(C)$ are the chords of $C$ and the edges joining $C$
to vertices outside $C$. Each vertex of $C$ has degree one in $G-E(C)$,
so a colouring of these edges is proper as soon as it is proper at the
vertices outside $C$. At such a vertex the number of edges leading to
$C$ equals the number of colours still unused, and we give these edges
the unused colours. The chords receive arbitrary colours. Hence (ii) and
(iii) are equivalent.

The graph $G/C$ has the same edges as $G-E(C)$, and a vertex outside $C$
is incident with the same edges in both graphs. Hence a nowhere-zero
$\K$-flow on $G/C$ is a proper $3$-edge-colouring of $G-E(C)$.
Conversely, let $f$ be a proper $3$-edge-colouring of $G-E(C)$. Then
$f$ satisfies the flow condition at every vertex outside $C$. In the
sum of these conditions, each edge with both ends outside $C$
contributes twice, so the values of $f$ on the edges joining $C$ to
vertices outside $C$ sum to zero. The other edges at the contracted
vertex of $G/C$ are loops, which also contribute twice. Thus $f$
satisfies the flow condition at the contracted vertex as well and is a
nowhere-zero $\K$-flow on $G/C$. Hence (iii) and (iv) are equivalent.

Assume (iii), and let $f$ be a proper $3$-edge-colouring of $G-E(C)$.
Let $v_0,\dots,v_{n-1}$ be the vertices of $C$ in cyclic order and
$e_0,\dots,e_{n-1}$ its edges, where $e_i$ joins $v_i$ to $v_{i+1}$ and
indices are read modulo $n$. Let $a_i$ be the edge of $G$ outside $C$ at
$v_i$; a chord of $C$ occurs as $a_i$ for two indices $i$. For a
component $B$ of $G-E(C)$ let $I_B=\{i:v_i\in V(B)\}$.
Adding the flow conditions at the vertices of $B$ outside $C$ gives
\begin{equation}\label{eq:boundarysum}
  \sum_{i\in I_B}f(a_i)=0,
\end{equation}
where the two terms belonging to a chord cancel.

The linear map $\rho:\K\to\K$ given by $\rho(r,s)=(s,r+s)$ satisfies
$\rho^3=1$ and $1+\rho+\rho^2=0$, and it permutes the three nonzero
vectors cyclically. We apply \cref{lem:word} to the set $U$ of
components of $G-E(C)$ and the cyclic sequence in which $w_i$ is the
component containing $v_i$, so that $I_B$ is the set of positions of
$B$. We take $\Sigma=\{0,1,2\}$ and
\[
  \Delta_{B,t}(i)=\rho^t f(a_i).
\]
The first condition in \eqref{eq:patterns} follows from
\eqref{eq:boundarysum}, and the second from $1+\rho+\rho^2=0$. The lemma
provides an element $t_B\in\Sigma$ for every component $B$ and vectors
$x_0,\dots,x_{n-1}\in\K$. Define $\varphi:E(G)\to\K$ by
$\varphi(e_i)=x_i$ and by $\varphi(e)=\rho^{t_B}f(e)$ for every edge $e$
of a component $B$ of $G-E(C)$. Then $\varphi$ is a $\K$-flow on $G$. At
a vertex outside $C$ the flow condition holds because $\rho^{t_B}$ is
linear. At $v_i$, which lies in the component $B=w_i$, it reads
$x_{i-1}+x_i+\rho^{t_B}f(a_i)=0$ and holds by the choice of the vectors
$x_i$.

Let $Z_0$ be the set of edges $e$ with $\varphi(e)=0$. Since $\varphi$
is nonzero outside $C$, all edges of $Z_0$ lie on $C$, and $Z_0$ is a
matching because $x_{i-1}\ne x_i$ for every $i$. Let $B$ be a component
of $G-E(C)$. A vertex $v_i$ with $i\in I_B$ is an end of an edge of
$Z_0$ exactly when one of $x_{i-1},x_i$ is zero. By \cref{lem:word} the
zero vector occurs an even number of times among the vectors
$x_{i-1},x_i$ with $i\in I_B$, so $B$ contains an even number of ends of
edges of $Z_0$. By \cref{lem:join} there is a set
$J\subseteq E(G)\setminus E(C)$ whose boundary is the set of ends of the
edges of $Z_0$. Put
\[
  Y=Z_0\cup J,\qquad Z=C\sd Y.
\]
Then $Y$ and $Z$ are cycles, $Y\cap C=Z_0$, and $Z$ contains no edge of
$Z_0$.

The cycles $C$ and $Y$ have exactly the edges of $Z_0$ in common, and
$\varphi$ restricts to a nowhere-zero $\K$-flow on $G-Z_0$. By
\citep[Theorem~2.2]{Xu14}, the pair $C,Y$ therefore extends to a
five-cycle double cover of $G$; for cubic graphs this construction is due
to Hoffmann-Ostenhof \citep{HO13}. Explicitly, let
$\varphi=(\varphi_1,\varphi_2)$, and let $D_1$, $D_2$ and $D_3$ be the
supports of $\varphi_1$, $\varphi_2$ and $\varphi_1+\varphi_2$. Then the
cover consists of $C$, $Y$, $Z\sd D_1$, $Z\sd D_2$ and $Z\sd D_3$.
Indeed, an edge in $Z_0$ lies only in $C$ and $Y$. Every other edge
lies in two of the $D_i$. Taking symmetric differences with $Z$
reduces this count to one precisely on the edges covered by exactly
one of $C$ and $Y$.
\end{proof}

The parity condition for $Z_0$ obtained in this proof also occurs in
the work of Hu\v{s}ek and \v{S}\'amal \bothcite{HS26} on circuit double
covers. Let $\mathbf 1_C$
be the indicator function of $E(C)$. Then $(\mathbf 1_C,\varphi)$ is a
nowhere-zero $\F^3$-flow on $G$, the edges on which it takes the value
$(1,0,0)$ are those of $Z_0$, and the statement that every component of
$G-E(C)$ contains an even number of ends of edges of $Z_0$ is
condition~2 of \citep[Theorem~3.16]{HS26} for this flow. By that
theorem the condition is equivalent to the solvability of the system of
equations from which Hu\v{s}ek and \v{S}\'amal obtain five-cycle double
covers, and the set $J$ of our proof is an edge set as in their
condition~3.

\Needspace{6\baselineskip}
\criticalpermutation*
\begin{proof}
Let $G$ be a graph in one of the two classes and let $C$ be a circuit of
$G$. A cubic permutation graph is connected, so \cref{thm:exact} applies
in both cases, and it suffices to show that $G-V(C)$ is
$3$-edge-colourable.

Suppose that $G$ is critical, and let $uv$ be an edge of $C$. The graph
$G-\{u,v\}$ is $3$-edge-colourable and contains $G-V(C)$.

Suppose that $G$ is a cubic permutation graph with a $2$-factor
consisting of the induced circuits $A$ and $B$, and let $M$ be the
perfect matching formed by the other edges. If $C$ is one of $A$ and
$B$, then $G-V(C)$ is the other, and a circuit is $3$-edge-colourable.
Otherwise $C$ has a vertex on $A$ and a vertex on $B$, because the only
circuit of $G$ with all its vertices on the induced circuit $A$ is $A$
itself, and likewise for $B$. Then every component of $A-V(C)$ and of
$B-V(C)$ is a path. Colouring the edges of each path alternately with
$1$ and $2$, and the edges of $M$ that belong to $G-V(C)$ with $3$,
gives a proper $3$-edge-colouring of $G-V(C)$.

In each case \cref{thm:exact} provides a five-cycle double cover of $G$
with $C$ as a member. Critical snarks and permutation snarks belong to
the two classes, which gives the second assertion.
\end{proof}

\section{Circuits meeting the hexagon}\label{sec:hexagon}

In this section and the next, $G$ is a connected cubic graph with an
induced hexagon $H=v_0v_1\dots v_5v_0$, and $f$ is a proper
$3$-edge-colouring of $G-E(H)$ as in \cref{thm:hexagon}. Indices of
vertices and edges of $H$ are read modulo six. We write $e_i=v_iv_{i+1}$
for the edges of $H$ and $s_i=v_ix_i$ for the spoke at $v_i$, and we
call $x_i$ the \emph{outer end} of $s_i$. Thus
\begin{equation}\label{eq:hexword}
  \bigl(f(s_0),\dots,f(s_5)\bigr)=(1,1,2,2,3,3);
\end{equation}
see Figure~\hyperlink{gp:fig:hexagon}{1}. No outer end lies on $H$, because $H$ is
induced. Two spokes may have the same outer end, and in the parity
arguments below such a vertex is counted once for each spoke that ends
there. This section deals with the circuits of $G$ that have a vertex
in common with $H$.

\begin{figure}[htbp]
\hypertarget{gp:fig:hexagon}{}%
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small}]
  \foreach \i in {0,...,5} {
    \coordinate (v\i) at ({90-60*\i}:1.05);
    \coordinate (x\i) at ({90-60*\i}:1.7);
    \fill (v\i) circle (1.4pt);
    \node at ({90-60*\i}:.77) {$v_{\i}$};
    \draw (v\i)--(x\i);
    \node at ({60-60*\i}:1.2) {$e_{\i}$};
  }
  \foreach \i/\j in {0/1,2/3,4/5} {\draw[very thick] (v\i)--(v\j);}
  \foreach \i/\j in {1/2,3/4,5/0} {\draw (v\i)--(v\j);}
  \foreach \i/\c in {0/1,1/1,2/2,3/2,4/3,5/3} {
    \node at ({90-60*\i}:1.98) {$\c$};
  }
  \fill (x0) circle (1.4pt);
  \node[anchor=east,inner sep=2.5pt] at (x0) {$x_0$};
  \node[anchor=west,inner sep=2.5pt] at (90:1.38) {$s_0$};
\end{tikzpicture}
\caption{\raggedright The hexagon $H$ and the colours of its spokes. The
thick edges $e_0,e_2,e_4$ have spokes of the same colour at both ends;
the thin edges $e_1,e_3,e_5$ form the set $N$ of
Section~\ref{sec:factors}.}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:hexagon}{}\fi

\subsection{Three $2$-factors}\label{sec:factors}

The colouring $f$ determines three perfect matchings $M_1,M_2,M_3$ of
$G$. For each of the edges $e_0,e_2,e_4$, the spokes at its two ends
have the same colour, which is $1$, $2$ and $3$ for the three edges.
For $i\in\{1,2,3\}$ let $M_i$ consist of the edges outside $H$ of
colour $i$ together with the two edges among $e_0,e_2,e_4$ at whose ends
the spokes have a colour other than $i$. Every vertex outside $H$ is
incident with exactly one edge of colour $i$, and a vertex of $H$ is
incident with exactly one edge of $M_i$: its spoke if this has colour
$i$, and one of $e_0,e_2,e_4$ otherwise. Hence $M_i$ is a perfect
matching. Put
\[
  B_i=E(G)\setminus M_i,\qquad N=\{e_1,e_3,e_5\}.
\]
Each $B_i$ is a $2$-factor of $G$, and $N$ consists of the edges of $H$
whose ends have spokes of different colours. An edge outside $H$ lies in
exactly two of $B_1,B_2,B_3$, each of the edges $e_0,e_2,e_4$ lies in
exactly one, and each edge of $N$ lies in all three.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:alternating}
If $F$ is a cycle of $G$ and $F\cap E(H)=N$, then
\begin{equation}\label{eq:alternating}
  F,\quad H,\quad F\sd B_1,\quad F\sd B_2,\quad F\sd B_3
\end{equation}
is a five-cycle double cover of $G$.
\end{lemma}

\begin{proof}
All five members are cycles. Let $e$ be an edge of $G$. If $e$ lies
outside $H$, it lies in two of the $B_i$. It then lies either in $F$ and
in exactly one of the cycles $F\sd B_i$, or outside $F$ and in exactly
two of the cycles $F\sd B_i$. If $e$ is one of $e_0,e_2,e_4$, it lies in
$H$, outside $F$ and in exactly one $B_i$, hence in exactly one of the
cycles $F\sd B_i$. If $e\in N$, it lies in $F$, in $H$ and in all three
$B_i$, hence in none of the cycles $F\sd B_i$.
\end{proof}

We shall apply \cref{lem:alternating} to $F=C\cup D$, where $C$ is a
circuit and $D$ is a cycle vertex-disjoint from $C$. Then $C$ is a
component of the first member of \eqref{eq:alternating}.

\subsection{The common vertices of the circuit and the hexagon}

Let $C$ be a circuit of $G$ that has a vertex in common with $H$. At a
common vertex, two of the three incident edges belong to $C$ and two
belong to $H$. Hence $C$ and $H$ have a common edge there, and the other
end of this edge is again a common vertex. It follows that either $C$
and $H$ have at least three common vertices, or their common vertices
are the two ends of a single common edge. We treat the first
possibility, and then the second according to whether the common edge
lies in $N$.

Suppose first that $C$ and $H$ have at least three common vertices. Then
$H-V(C)$ has at most three vertices, and each of its components is a
path. We extend the restriction of $f$ to the edges of $G-V(C)$ outside
$H$ by colouring these paths. The edge of a path with two vertices can
be given a colour different from those of the spokes at its ends.
Consider a path $v_kv_{k+1}v_{k+2}$, and let $a,b,c$ be the colours of
the spokes at its vertices. These are three consecutive terms of the
cyclic sequence \eqref{eq:hexword}, so either $a=b\ne c$ or $a\ne b=c$.
In the first case colour $e_{k+1}$ with the colour different from $b$
and $c$, and $e_k$ with $c$; the second case is symmetric. The colouring
obtained is proper, and it stays proper when some of the spokes
concerned have their outer ends on $C$ and are absent from $G-V(C)$.
Thus $G-V(C)$ is $3$-edge-colourable, and by \cref{thm:exact} the
circuit $C$ is a member of a five-cycle double cover.

Suppose next that the common vertices of $C$ and $H$ are the ends of
$e_j$, where $j$ is even. Then $H-V(C)$ is a path with four vertices.
After a cyclic relabelling of the colours, the spokes along this path
have the colours $2,2,3,3$, and its three edges can be coloured
$3,1,2$, in this order. Again $G-V(C)$ is $3$-edge-colourable, and
\cref{thm:exact} applies.

Suppose finally that the common vertices of $C$ and $H$ are the ends of
an edge of $N$. We renumber the vertices of $H$ and permute the colours
so that this edge is $e_0$ and the colours of the spokes at
$v_0,\dots,v_5$ are
\begin{equation}\label{eq:shiftedword}
  (1,2,2,3,3,1).
\end{equation}
We keep this numbering until the end of the section. The renumbering
changes neither the set $N$ nor the family $\{B_1,B_2,B_3\}$; in the new
numbering $N=\{e_0,e_2,e_4\}$. The circuit $C$ contains $e_0$ and no other
edge of $H$, and $H-V(C)$ is the path $v_2v_3v_4v_5$. Let
$R=G-V(C\cup H)$. Each of the outer ends $x_2,\dots,x_5$ lies on $C$ or
in $R$.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:fourterm}
Let $C$ be a circuit of $G$ whose common vertices with $H$ are $v_0$ and
$v_1$, the spokes being coloured as in \eqref{eq:shiftedword}. Then at
least one of the following holds.
\begin{enumerate}
\item The graph $G-V(C)$ has a proper $3$-edge-colouring.
\item The graph $G$ has a cycle $D$, vertex-disjoint from $C$, such that
$D\cap E(H)=\{e_2,e_4\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that $x_2,\dots,x_5$ all lie in $R$ and that every
component of $R$ contains an even number of them. The edge set
\[
  Q=\{s_2,s_3,s_4,s_5,e_2,e_4\}
\]
contains exactly two edges at each of $v_2,\dots,v_5$, and its boundary
is the set $T$ of the vertices that occur an odd number of times among
$x_2,\dots,x_5$. Every component of $R$ contains an even number of
vertices of $T$, so by \cref{lem:join} there is a set $J\subseteq E(R)$
with boundary $T$. Then $D=Q\cup J$ is a cycle of $G$ that is
vertex-disjoint from $C$ and satisfies $D\cap E(H)=\{e_2,e_4\}$.

In the other cases we change the colour of one spoke and obtain a proper
$3$-edge-colouring of $G-V(C)$. For each $t\in\{2,\dots,5\}$, the row of
$x_t$ in Table~\hyperlink{gp:tab:fourterm}{1} lists colours for the spokes at
$v_2,v_3,v_4,v_5$, which differ from those in \eqref{eq:shiftedword}
only at $s_t$, and colours for the edges $e_2,e_3,e_4$, in this order.
In each row the three edges at $v_3$ have distinct colours, as have
those at $v_4$, and the two edges at $v_2$ have different colours, as
have those at $v_5$. Consequently, if the edges of $G-V(C)$ outside $H$
are properly coloured in such a way that those of the spokes
$s_2,\dots,s_5$ that are present have the colours of one row, then this
row extends the colouring to a proper $3$-edge-colouring of $G-V(C)$.

\begin{table}[htbp]
\hypertarget{gp:tab:fourterm}{}%
\centering
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Outer end & New spoke colours at $v_2,v_3,v_4,v_5$ & Colours of $e_2,e_3,e_4$\\
\midrule
$x_2$ & $1,3,3,1$ & $2,1,2$\\
$x_3$ & $2,2,3,1$ & $3,1,2$\\
$x_4$ & $2,3,1,1$ & $1,2,3$\\
$x_5$ & $2,3,3,2$ & $1,2,1$\\
\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\raggedright The colourings in the proof of \cref{lem:fourterm}.}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:fourterm}{}\fi

If some $x_t$ lies on $C$, then $s_t$ is absent from $G-V(C)$, and the
restriction of $f$ is a colouring of this kind for the row of $x_t$.

Otherwise $x_2,\dots,x_5$ all lie in $R$, and some component of $R$
contains an odd number of them, that is, one or three. Hence this
component or the union of the other components of $R$ contains exactly
one of them, say $x_t$; let $W$ be its vertex set. Let $\tau$ be the
transposition that exchanges the colour of $s_t$ in
\eqref{eq:shiftedword} with its colour in the row of $x_t$, and apply
$\tau$ to the colour of every edge of $G-V(C)$ outside $H$ that has an
end in $W$. These edges are $s_t$ and the edges of $R$ with both ends in
$W$. The new colouring is therefore proper at every vertex outside $H$,
and among $s_2,\dots,s_5$ only $s_t$ has changed its colour, so the row
of $x_t$ applies.
\end{proof}

If the first alternative of \cref{lem:fourterm} holds, then $C$ is a
member of a five-cycle double cover by \cref{thm:exact}. If the second
holds, then $F=C\cup D$ is a cycle with $F\cap E(H)=\{e_0,e_2,e_4\}=N$,
and \cref{lem:alternating} gives a five-cycle double cover in which $C$
is a component of the member $F$.

\section{Circuits disjoint from the hexagon}\label{sec:disjoint}

We keep $G$, $H$ and $f$ as in \cref{sec:hexagon}, with the numbering of
\eqref{eq:hexword}. Let $C$ be a circuit of $G$ that is vertex-disjoint
from $H$, and let $R=G-V(C\cup H)$, so that each outer end $x_i$ lies on
$C$ or in $R$. We show that $C$ or $C\cup H$ is a member of a
five-cycle double cover of $G$. There are three cases. If the outer
ends of two spokes of the same colour lie in one component of $R$
(Section~\ref{sec:samecolour}), or if the six outer ends lie in three
components of $R$, each of which contains the outer ends of the spokes
at two opposite vertices of $H$ (Section~\ref{sec:opposite}), we obtain
a cover with $C\cup H$ as a member. In every other case $G-V(C)$ is
$3$-edge-colourable (Section~\ref{sec:permuting}), and \cref{thm:exact}
applies. A cover with the member $C\cup H$ is obtained by replacing $H$
with a smaller graph, covering the cubic graph that results, and then
restoring $H$. The next two lemmas describe the last two steps.

The first lemma is the case of \citep[Theorem~2.2]{Xu14} in which two
vertex-disjoint cycles of a $3$-edge-coloured cubic graph are
prescribed. We give the cover and its verification, because we need to
know which members contain a given edge.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:toggle}
Let $K$ be a cubic graph with a proper $3$-edge-colouring, and for
$i\in\{1,2,3\}$ let $B_i$ be the union of the two colour classes other
than that of colour $i$. If $C$ and $D$ are vertex-disjoint cycles of
$K$, then
\begin{equation}\label{eq:toggle}
 C,\quad D,\quad B_1\sd C\sd D,\quad
 B_2\sd C\sd D,\quad B_3\sd C\sd D
\end{equation}
is a five-cycle double cover of $K$.
\end{lemma}

\begin{proof}
The five members are cycles. An edge of colour $j$ lies in $B_i$ exactly
when $i\ne j$. If it belongs to $C\cup D$, it lies in exactly one of $C$
and $D$, in $B_j\sd C\sd D$, and in no other member. Otherwise it lies
in the two members $B_i\sd C\sd D$ with $i\ne j$ and in no other.
\end{proof}

We describe cycle double covers by labels. When the members of a family
of edge sets of a graph are indexed, the \emph{label} of an edge is the
set of indices of the members that contain it. A cycle double cover thus
amounts to a labelling of the edges by pairs of indices such that, at
each vertex, every index occurs in the labels of an even number of the
incident edges; the member with index $k$ consists of the edges whose
label contains $k$.

\Needspace{5\baselineskip}
\begin{lemma}[Restoring the hexagon]\label{lem:restore}
Suppose that the edges of $G$ outside $H$ are labelled by pairs of
indices in such a way that, at every vertex outside $H$, each index
occurs in the labels of an even number of the incident edges. Suppose
further that the labels of the spokes $s_0,\dots,s_5$ are
\[
 \{p,q_1\},\{p,q_1\},\{p,q_2\},\{p,q_2\},\{p,q_3\},\{p,q_3\},
\]
in this order, where $p,q_1,q_2,q_3$ are distinct indices. Let $h$ be a
new index, and label the edges $e_0,\dots,e_5$ by
\begin{equation}\label{eq:restore}
 \{q_1,h\},\{p,h\},\{q_2,h\},\{p,h\},\{q_3,h\},\{p,h\}.
\end{equation}
Then the labels define a cycle double cover of $G$ whose member with
index $h$ is $H$. If, for an index $k$ different from $p,q_1,q_2,q_3$, the
edges outside $H$ with $k$ in their label form a circuit $C$ disjoint
from $H$, then $C$ is the member with index $k$.
\end{lemma}

\begin{proof}
Every edge of $G$ now has a label consisting of two indices. At a vertex
outside $H$ every index occurs an even number of times by hypothesis. At
$v_0$ the three labels are $\{p,q_1\}$, $\{q_1,h\}$ and $\{p,h\}$. In the
same way, the labels at each vertex of $H$ are the three pairs from a
set of three indices, so that every index occurs there twice or not at
all. Hence the labels define a cycle double cover of $G$. The index $h$
occurs exactly on the edges of $H$, and an index different from
$p,q_1,q_2,q_3,h$ occurs on no edge of $H$.
\end{proof}

We use \cref{lem:restore} twice, each time as follows. The labels come
from a five-cycle double cover, with indices $\mathsf c,\mathsf d,1,2,3$,
of a cubic graph obtained from $G$ by replacing $H$, and $C$ is its
member with index $\mathsf c$. The lemma then gives a cycle double cover
of $G$ with six members, two of which are $C$ and $H$. As $C$ and $H$
are vertex-disjoint, replacing these two members by the single member
$C\cup H$ gives a five-cycle double cover of $G$ in which $C$ is a
component of a member.

\subsection{Two spokes of the same colour ending in one component}\label{sec:samecolour}

Suppose that, for some $j\in\{0,1,2\}$, the outer ends $x_{2j}$ and
$x_{2j+1}$ of the two spokes of colour $j+1$ lie in the same component
of $R$. A rotation of the indices by an even number, followed by a
cyclic permutation of the colours, preserves \eqref{eq:hexword}, so we
may assume that $j=0$.

Let $K$ be the graph obtained from $G-V(H)$ by adding, for each
$k\in\{0,1,2\}$, a new edge $g_k$ that joins $x_{2k}$ to $x_{2k+1}$ and
has colour $k+1$. Two spokes of the same colour have distinct outer
ends, since $f$ is proper. Hence $K$ is a loopless cubic graph, the
colouring $f$ together with the colours of the new edges is a proper
$3$-edge-colouring of $K$, and $C$ is a circuit of $K$.

A path in $R$ from $x_0$ to $x_1$ forms, together with $g_0$, a circuit
$D$ of $K$ that is vertex-disjoint from $C$. We apply \cref{lem:toggle}
to $K$, $C$ and $D$, giving $C$ the index $\mathsf c$, $D$ the index
$\mathsf d$ and $B_i\sd C\sd D$ the index $i$. By the proof of the
lemma, $g_0$ has the label $\{\mathsf d,1\}$, while $g_1$ and $g_2$,
which lie outside $C\cup D$, have the labels $\{1,3\}$ and $\{1,2\}$. We
now label the edges of $G$ outside $H$: an edge of $K$ keeps its label,
and the spokes $s_{2k}$ and $s_{2k+1}$ receive the label of $g_k$. At
every vertex outside $H$ each index still occurs an even number of
times, and the labels of $s_0,\dots,s_5$ are
\[
 \{\mathsf d,1\},\{\mathsf d,1\},
 \{1,3\},\{1,3\},\{1,2\},\{1,2\}.
\]
Hence \cref{lem:restore} applies with $p=1$ and
$(q_1,q_2,q_3)=(\mathsf d,3,2)$, and we obtain a five-cycle double cover
of $G$ with $C\cup H$ as a member.

\subsection{Permuting colours in the components}\label{sec:permuting}

Suppose now that for no $j\in\{0,1,2\}$ the outer ends $x_{2j}$ and
$x_{2j+1}$ lie in the same component of $R$. Let
$\mathcal P$ be the partition of $\{0,\dots,5\}$ in which two distinct
positions $i$ and $i'$ belong to the same block if and only if $x_i$
and $x_{i'}$ lie in the same component of $R$. A position $i$ with $x_i$
on $C$ thus forms a block by itself, and no block of $\mathcal P$
contains $\{0,1\}$, $\{2,3\}$ or $\{4,5\}$. We call
$\bigl\{\{0,3\},\{1,4\},\{2,5\}\bigr\}$ the \emph{opposite-pair
partition}.

The colours can be permuted independently on the blocks. Let a
permutation $\pi_X$ of the three colours be given for each block $X$ of
$\mathcal P$. For each component of $R$ that contains outer ends, apply
$\pi_X$, where $X$ is the corresponding block, to the colour of every
edge of $G-V(C)$ outside $H$ that has an end in this component. This
yields a proper colouring of the edges of $G-V(C)$ outside $H$ in which
every spoke $s_i$ that is present has the colour $\pi_X(f(s_i))$, where
$X$ is the block containing $i$. The spokes with outer ends on $C$ are
absent from $G-V(C)$. The colouring therefore extends to a proper
$3$-edge-colouring of $G-V(C)$ as soon as the permutations $\pi_X$ and
colours for the edges of $H$ can be chosen as in the following lemma.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:partition}
Let $\mathcal P$ be a partition of $\{0,\dots,5\}$ none of whose blocks
contains $\{0,1\}$, $\{2,3\}$ or $\{4,5\}$, and suppose that
\[
 \mathcal P\ne\bigl\{\{0,3\},\{1,4\},\{2,5\}\bigr\}.
\]
Then there are a permutation $\pi_X$ of the colours $1,2,3$ for each
block $X$ of $\mathcal P$ and colours for the edges $e_0,\dots,e_5$ such
that, for every $i$, the colour $\pi_X(f(s_i))$, where $X$ is the block
containing $i$, and the colours of $e_{i-1}$ and $e_i$ are three
distinct colours.
\end{lemma}

\begin{proof}
If the assertion holds for a partition, it holds for every refinement of
that partition, with the same colours and with each permutation taken
from the block that contains the given one.

Suppose first that $\mathcal P$ is not a refinement of the opposite-pair
partition. If none of the pairs $\{0,1\}$, $\{2,3\}$, $\{4,5\}$ has one
element in each of two given blocks of $\mathcal P$, then the union of
these blocks contains none of the three pairs, and we merge them. After
finitely many such steps we arrive at a partition $\mathcal Q$, refined
by $\mathcal P$, in which no block contains one of the three pairs and
for any two blocks one of the pairs has one element in each. As there
are three pairs, $\mathcal Q$ has two blocks, or three blocks such that,
for any two of them, exactly one of the three pairs has one element in
each. There are four partitions of
the first kind and eight of the second. They are listed in the first
column of Table~\hyperlink{gp:tab:partition}{2}, where positions carrying the same
digit belong to the same block and the digits are assigned in order of
first occurrence.

\begin{table}[htbp]
\hypertarget{gp:tab:partition}{}%
\centering
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Partition & Spoke colours & Colours of $e_0,\dots,e_5$\\
\midrule
\word{010101} & \word{112332} & \word{231213}\\
\word{010110} & \word{122133} & \word{313212}\\
\word{010212} & \word{112332} & \word{231213}\\
\word{010221} & \word{122133} & \word{313212}\\
\word{011001} & \word{132231} & \word{213123}\\
\word{011010} & \word{113223} & \word{321312}\\
\word{011202} & \word{112332} & \word{231213}\\
\word{011220} & \word{123123} & \word{312312}\\
\word{012012} & \multicolumn{2}{c}{opposite-pair partition}\\
\word{012021} & \word{113223} & \word{321312}\\
\word{012102} & \word{122133} & \word{313212}\\
\word{012120} & \word{113223} & \word{321312}\\
\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\raggedright The partitions $\mathcal Q$ in the proof of
\cref{lem:partition}.}
\end{table}
\ifnum\value{table}=2\relax\else
  \PackageError{graph-puzzles}{Check references to tab:partition}{}\fi

Since $\mathcal P$ refines $\mathcal Q$, the partition $\mathcal Q$ is
different from the opposite-pair partition. In each of the other eleven
rows of the table, the second column gives colours for the spokes and
the third gives
colours for $e_0,\dots,e_5$. Within every block, two positions have
equal colours in the second column exactly when their spokes have equal
colours under $f$. The colours in the second column therefore arise from
$1,1,2,2,3,3$ by a permutation of the colours on each block. At every
vertex $v_i$, the colour of the spoke in the second column and the
colours of $e_{i-1}$ and $e_i$ are distinct. This proves the assertion
for $\mathcal Q$, and hence for $\mathcal P$.

Suppose now that $\mathcal P$ is a proper refinement of the
opposite-pair partition. Then $i$ and $i+3$ lie in different blocks for
some $i$. A rotation of the indices by an even number, followed by a
cyclic permutation of the colours, preserves \eqref{eq:hexword} and the
three pairs, so we may assume that $i=0$. Then $\{0\}$ and $\{3\}$ are
blocks of $\mathcal P$, and $\mathcal P$ refines the partition
$\bigl\{\{0,2,5\},\{1,3,4\}\bigr\}$. This is the partition in the
second row of the table, for which the assertion has been proved, so it
holds for $\mathcal P$ as well.
\end{proof}

If $\mathcal P$ is different from the opposite-pair partition, then
\cref{lem:partition} and the preceding discussion give a proper
$3$-edge-colouring of $G-V(C)$, and $C$ is a member of a five-cycle
double cover by \cref{thm:exact}.

\subsection{Three pairs of opposite vertices}\label{sec:opposite}

It remains to consider the case in which $\mathcal P$ is the
opposite-pair partition. Then all six outer ends lie in $R$, and for
$i\in\{0,1,2\}$ the outer ends $x_i$ and $x_{i+3}$ lie in a component
$R_i$ of $R$, the components $R_0,R_1,R_2$ being distinct. Let $K$ be
obtained from $G-V(H)$ by adding a vertex $z$, three vertices
$w_0,w_1,w_2$ adjacent to $z$, and, for each $i\in\{0,1,2\}$, an edge
from $w_i$ to $x_i$ with the colour of $s_i$ and an edge from $w_i$ to
$x_{i+3}$ with the colour of $s_{i+3}$. These two colours are $1,2$ for
$i=0$, $1,3$ for $i=1$ and $2,3$ for $i=2$, and we give $zw_0$, $zw_1$
and $zw_2$ the colours $3$, $2$ and $1$. Then $K$ is a cubic graph with
a proper $3$-edge-colouring, and $C$ is a circuit of $K$.

For $i\in\{0,1,2\}$, a path in $R_i$ from $x_i$ to $x_{i+3}$, of length
zero if $x_i=x_{i+3}$, forms together with the two edges from $w_i$ to
its ends a circuit $D_i$ of $K$. The circuits $D_0,D_1,D_2$ are
vertex-disjoint from one another and from $C$. Let
$D=D_0\cup D_1\cup D_2$, and apply \cref{lem:toggle} to $K$, $C$ and $D$
with the indices $\mathsf c,\mathsf d,1,2,3$ as before. The six edges
that replace the spokes belong to $D$, so such an edge of colour $j$ has
the label $\{\mathsf d,j\}$. We label the edges of $G$ outside $H$ by
letting the edges of $G-V(H)$ keep their labels and giving each spoke
the label of the edge that replaces it. At every vertex outside $H$
each index occurs an even number of times, and the labels of
$s_0,\dots,s_5$ are
\[
 \{\mathsf d,1\},\{\mathsf d,1\},
 \{\mathsf d,2\},\{\mathsf d,2\},
 \{\mathsf d,3\},\{\mathsf d,3\}.
\]
By \cref{lem:restore} with $p=\mathsf d$ and $(q_1,q_2,q_3)=(1,2,3)$,
we obtain a five-cycle double cover of $G$ with $C\cup H$ as a member.

\Needspace{9\baselineskip}
\section{The hexagon theorem and colouring defect three}\label{sec:conclusion}

\inducedhexagon*
\begin{proof}
Let $C$ be a circuit of $G$. If $C$ has a vertex in common with $H$,
then by \cref{sec:hexagon} either $C$ is a member of a five-cycle double
cover, or $C$ is a component of the member $C\cup D$ of a cover as in
\cref{lem:alternating}, where $D$ is a cycle vertex-disjoint from $C$.
If $C$ is vertex-disjoint from $H$, then by \cref{sec:disjoint} one of
$C$ and $C\cup H$ is a member of a five-cycle double cover. In each
case $C$ is a component of a member of a five-cycle double cover.
\end{proof}

\Needspace{3\baselineskip}
\defectthree*
\begin{proof}
Let $G$ be a snark with $\df(G)=3$. By \citep[Theorem~3.3]{KMNS24}, $G$
contains an induced hexagon $H$ such that $G-E(H)$ has a proper
$3$-edge-colouring in which the spokes of $H$ receive the colours
$1,1,2,2,3,3$ in cyclic order. With the vertices of $H$ numbered
accordingly, \cref{thm:hexagon} applies.
\end{proof}

Together with the companion preprints \bothcite{U26b} and
\bothcite{U26c} of this series, \cref{thm:exact} describes the hexagons
of a snark that are members of five-cycle double covers. Following
\citep{KMNS24}, a \emph{$3$-array} of a cubic graph $G$ is a triple of
perfect matchings of $G$, which need not be distinct; it is
\emph{optimal} if it leaves $\df(G)$ edges uncovered, and its
\emph{core} is the subgraph of $G$ induced by the edges that lie in none or in at least two
of the three matchings. Let $G$ be a snark of colouring defect three. By
\citep[Theorem~3.3]{KMNS24}, the core of every optimal $3$-array of $G$
is a hexagon, and a hexagon of $G$ is called a \emph{core hexagon} if it
is the core of an optimal $3$-array of $G$. Every edge outside a core
hexagon $H$ lies in exactly one of the three matchings of such a
$3$-array, which therefore define a proper $3$-edge-colouring of
$G-E(H)$, and $H$ is a member of a five-cycle double cover by
\cref{thm:exact}. By \citep[Theorem~1.2]{U26b} there is such a cover
whose members can be directed so that every edge is traversed once in
each direction.

Conversely, by \citep[Theorem~1.4]{U26c}, if $H$ is a hexagon of an
arbitrary snark $G$ and $G-V(H)$ is $3$-edge-colourable, then
$\df(G)=3$ and $H$ is a core hexagon of $G$. Hence a hexagon $H$ of a
snark $G$ is a member of a five-cycle double cover if and only if
$\df(G)=3$ and $H$ is a core hexagon of $G$. In particular, no hexagon
of a snark of colouring defect at least four is a member of a
five-cycle double cover. This consequence also follows from
\citep[Corollary~1.5]{U26c} and the implication from (i) to (ii) in
\cref{thm:exact}, a special case of \citep[Theorem~2.4]{Xu14}.

Finally, if the graph $G$ of \cref{thm:hexagon} is a snark, then its
hexagon $H$ is a core hexagon: the matchings
$M_1,M_2,M_3$ of \cref{sec:hexagon} leave exactly the three edges of $N$
uncovered, so that $\df(G)=3$ and these matchings form an optimal
$3$-array, and its core is $H$.

\Needspace{7\baselineskip}
\appendix
\section{Relationships between snark classes}\label{app:snark-classes}

Figure~\hyperlink{gp:fig:snark-classes}{2} shows how the classes of snarks considered in
this paper are related to one another and to some further classes,
which we now define. A snark $G$ is \emph{bicritical} if $G-\{u,v\}$ is
$3$-edge-colourable for every pair of distinct vertices $u$ and $v$.
Criticality requires this only for adjacent pairs, so every bicritical
snark is critical.

\begin{figure}[htbp]
\hypertarget{gp:fig:snark-classes}{}%
\centering
\begin{tikzpicture}[
  x=25mm,y=13mm,
  every node/.style={font=\small},
  class/.style={draw,rounded corners=2pt,align=center,
    minimum height=10mm,inner xsep=4pt},
  inclusion/.style={-{Stealth[length=5pt]},line width=.6pt},
  conjecture/.style={inclusion,dashed}]
  \node[class] (hypo) at (0,0) {Hypohamiltonian};
  \node[class] (bicrit) at (1.15,0) {Bicritical};
  \node[class] (crit) at (2.3,0) {Critical};
  \node[class] (defectthree) at (2,-2) {Colouring\\defect $3$};
  \node[class] (defectfive) at (3,-3) {Colouring\\defect $\leq5$};
  \node[class] (perm) at (0,-4) {Permutation};
  \node[class] (nonstrong) at (4,-4) {Non-strong};
  \draw[inclusion] (hypo) -- (bicrit);
  \draw[inclusion] (bicrit) -- (crit);
  \draw[conjecture] (perm) -- (bicrit);
  \draw[conjecture] (crit) -- (defectfive);
  \draw[conjecture] (perm) -- (defectfive);
  \draw[inclusion] (defectthree) -- (defectfive);
  \draw[inclusion] (defectfive) -- (nonstrong);
  \draw[inclusion] (crit) -- (nonstrong.north);
  \draw[inclusion] (perm) -- (nonstrong);
\end{tikzpicture}
\caption{\raggedright Arrows point to containing classes. Dashed
arrows indicate open cases (\cref{conj:defect-five,prop:perm-bicritical}).
Solid arrows denote known inclusions. For the arrow from defect at
most $5$ to non-strong snarks only a proof outline is published.}
\end{figure}
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:snark-classes}{}\fi

Every hypohamiltonian snark is bicritical \citep[Theorem~4.13]{S98},
and the Goldberg snarks on $22$ vertices are bicritical and are not
hypohamiltonian, as is remarked after that theorem. By Theorem~6.1 of
Chladn\'y and \v{S}koviera \bothcite{CS10} there are critical snarks
that are not bicritical on $n$ vertices for every even $n\ge32$, and
there are none on fewer vertices.

\Needspace{5\baselineskip}
Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera
\bothcite[0.8cm]{KMNS25} follow Jaeger in calling a snark $G$ \emph{strong} if,
for every edge $e$ of $G$, the cubic graph obtained from $G-e$ by
suppressing its two vertices of degree two is not $3$-edge-colourable.
A loop precludes a proper edge-colouring.
By Theorem~4 of M\'a\v{c}ajov\'a and \v{S}koviera \bothcite{MS21} this
holds if and only if, for every edge $uv$ of $G$, the graph $G-\{u,v\}$
is not $3$-edge-colourable. The equivalence goes back to Nedela and
\v{S}koviera, and the references are given in \citep{MS21}. A snark that is not
strong, which we call \emph{non-strong}, therefore has an edge $uv$ such
that $G-\{u,v\}$ is $3$-edge-colourable. In particular, every critical
snark is non-strong. Every permutation snark $G$ is non-strong as well.
If $uv$ is an edge joining its two induced circuits $A$ and $B$, then
$A-u$ and $B-v$ are paths; colouring their edges alternately with $1$
and $2$, and the other edges of $G-\{u,v\}$, which form a matching, with
$3$ gives a proper $3$-edge-colouring of $G-\{u,v\}$.

Every strong snark has colouring defect at least six. This is
\mbox{Theorem~1.1} of \citep{KMNS25}, whose authors sketch the proof and
announce a complete one. Consequently, every snark of colouring defect
at most five is non-strong. For colouring defect three this needs no
appeal to their theorem. By \citep[Theorem~3.3]{KMNS24}, such a snark
$G$ has a hexagon $H$ and a colouring $f$ as in \cref{sec:hexagon}, and
colouring $e_2,e_3,e_4$ with $3,1,2$ extends the restriction of $f$ to
a proper $3$-edge-colouring of $G-\{v_0,v_1\}$.

Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera conjectured
that every critical snark and every irreducible snark has colouring
defect three \citep[Conjectures~7.4 and~7.6]{KMNS24}; the irreducible
snarks are exactly the bicritical ones \citep[Theorem~6]{MS21}, a
result that also goes back to Nedela and \v{S}koviera. Steffen
conjectured that every hypohamiltonian snark has colouring defect three
\citep[Conjecture~4.1]{S15}. The hypohamiltonian permutation snarks
constructed in Theorems~1.1--1.3 of \bothcite{U26d} refute these three
conjectures.

The examples of cyclic edge-connectivity four are a family of snarks of
colouring defect four, with one member on $58+24t$ vertices for every
integer $t\ge0$, and snarks of colouring defect five on $90$ and $114$
vertices. Those of cyclic edge-connectivity five are a snark of
colouring defect four on $130$ vertices and snarks of colouring defect
five on $194$ and $226$ vertices. Colouring defect five thus occurs
among the hypohamiltonian, the bicritical, the critical and the
permutation snarks. All these snarks have girth five and contain no
hexagon, in accordance with \citep[Corollary~1.5]{U26c}, by which a
critical snark has colouring defect three if and only if it contains a
hexagon. By \cref{thm:classes}, every circuit of each of them is a
member of a five-cycle double cover.

The snarks on $58$, $90$, $130$ and $194$ vertices are available in the
House of Graphs under the identifiers
\href{https://houseofgraphs.org/graphs/58070}{58070},
\href{https://houseofgraphs.org/graphs/58245}{58245},
\href{https://houseofgraphs.org/graphs/58248}{58248} and
\href{https://houseofgraphs.org/graphs/58249}{58249}, in this order.

\Needspace{7\baselineskip}
\begin{conjecture}\label{conj:defect-five}
Every critical snark and every permutation snark has colouring defect
at most five.
\end{conjecture}

By the examples above, the bound five cannot be lowered, even for
hypohamiltonian permutation snarks of cyclic edge-connectivity five.
Colouring defect three does not imply criticality: the six cyclically
$4$-edge-connected snarks of girth at least five on $20$ vertices all
have this colouring defect, and exactly one of them is critical
\citep[Table~1]{KMNS24}.

For permutation snarks the conjecture is made without assuming that
they are critical, and it is an open problem whether every permutation
snark is critical. M\'a\v{c}ajov\'a and \v{S}koviera \bothcite{MS25}
report that no permutation snark is known that fails to be critical and
that all permutation snarks with fewer than $50$ vertices are
bicritical. Their Theorem~1.1 states that if some permutation snark is
not critical, then there is a permutation snark whose number of vertices
is congruent to $6$ modulo $8$. Asking for bicriticality does not
change the problem.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:perm-bicritical}
If every permutation snark is critical, then every permutation snark is
bicritical.
\end{proposition}

\begin{proof}
We prove the contrapositive. Let $G$ be a permutation snark that is not
bicritical, with a $2$-factor consisting of the
induced circuits $A$ and $B$, and let $x$ and $y$ be distinct vertices
such that $G-\{x,y\}$ is not $3$-edge-colourable. We construct a
permutation snark that is not critical. If $x$ lay on $A$ and $y$ on
$B$, then $A-x$ and $B-y$ would be paths, and colouring their edges
alternately with $1$ and $2$ and the other edges of $G-\{x,y\}$ with
$3$ would give a proper $3$-edge-colouring of this graph, as for the
edge $uv$ above. Hence $x$ and $y$ lie on the same circuit, say on $A$.
If they are adjacent, then $G$ itself is not critical. Suppose that they are
non-adjacent. Fix an orientation of $A$, and let $a$ and $b$ be the vertices preceding $x$ and $y$. Since
$x$ and $y$ are non-adjacent, the vertices $a,x,b,y$ are distinct, and $a$ and $b$ are non-adjacent. Let
$G'$ be obtained from $G$ by replacing the edges $ax$ and $by$ with new
edges $xy$ and $ab$. This turns $A$ into a circuit $A'$ on the same
vertex set, and $G'$ is a cubic permutation graph with the $2$-factor
formed by the induced circuits $A'$ and $B$. The graph $G'-\{x,y\}$
contains $G-\{x,y\}$, so neither it nor $G'$ is $3$-edge-colourable.
Every edge of $G'$ lies on a circuit, which for an edge outside $A'$ and
$B$ consists of this edge, a second such edge, and a path in each of
$A'$ and $B$. Colouring $A'$ and $B$ with three colours and their
joining edges with a fourth shows that the chromatic index is four.
Thus $G'$ is a permutation snark, and its adjacent
vertices $x$ and $y$ show that $G'$ is not critical.
\end{proof}

The graph $G'$ has the same vertices as $G$, so the statement also holds
for the permutation snarks of any fixed order.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}